\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,booktabs,hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{remark}{Remark}
\newcommand{\gam}{\gamma_{\{2\}}}

\title{The integer $\{2\}$-domination number of the $6\times n$ grid}
\author{Xiyao Song}
\address{School of Information Engineering, Liaodong University, Dandong, Liaoning, China}
\email{3315410575@qq.com}
\thanks{ORCID: 0009-0001-9676-1853.}
\date{\today}
\subjclass[2020]{05C69, 05C85}
\keywords{integer domination, $\{2\}$-domination, grid graph, transfer matrix, min-plus algebra}

\begin{document}
\begin{abstract}
Let $G_{6,n}=P_6\square P_n$ be the $6\times n$ grid graph and let
$\gam(G_{6,n})$ be its integer $\{2\}$-domination number: the minimum
weight of a function $f:V(G_{6,n})\to\mathbb{Z}_{\ge0}$ such that the sum
of $f$ over every closed neighbourhood is at least $2$. We prove that
\[
\gam(G_{6,n})=\left\lfloor\frac{41n+32}{15}\right\rfloor
\qquad\text{for every positive integer }n\ne16,
\]
while $\gam(G_{6,16})=46$, one more than the value $45$ given by the
formula. The proof is a finite-state transfer-matrix argument: for the
column-pair dynamic program $V_n$ with $3^6\times3^6=531441$ states, an
exact integer computation certifies the componentwise identity
$V_{46}=V_{31}+41$. Min-plus homogeneity then gives
$\gam(G_{6,n+15})=\gam(G_{6,n})+41$ for all $n\ge31$, and the remaining
widths are settled by the same dynamic program. A short, independently
runnable verification script accompanies this note.
\end{abstract}
\maketitle

\section{Introduction}

Integer domination was introduced by Domke, Hedetniemi, Laskar and
Fricke~\cite{Domke1991} and developed further by Bre\v{s}ar, Henning and
Klav\v{z}ar~\cite{Bresar2006}. For a graph $G$, an integer
$\{2\}$-dominating function is a map $f:V(G)\to\mathbb{Z}_{\ge0}$ such
that $f(N[v])\ge2$ for every vertex $v$, where $N[v]$ is the closed
neighbourhood of $v$; $\gam(G)$ denotes the minimum of $\sum_v f(v)$
over all such functions. Replacing any value $f(v)>2$ by $2$ preserves
every constraint and does not increase the weight, so we may and shall
assume $f(v)\in\{0,1,2\}$ throughout.

For grid graphs $G_{m,n}=P_m\square P_n$ with a fixed number $m$ of
rows, Lee and Liu~\cite{LeeLiu2025} determined $\gam(G_{1,n})$ and
$\gam(G_{2,n})$, gave an upper bound for $\gam(G_{3,n})$, and conjectured
exact formulas for three rows (their Conjecture~2.5) and for four rows
with $n\ge49$ (their Conjecture~3.7). Public finite-state certificates
and formalised proofs of both conjectures were recorded in
2026~\cite{MathDB,TruReTuring3,TruReTuring4}; these records have not, to
our knowledge, undergone journal peer review. For five rows, Fang
recently proved~\cite{Fang2026} that
$\gam(G_{5,n})=\lfloor(23n+26)/10\rfloor$, decreased by one at nine
exceptional widths. To the best of the author's knowledge, based on literature searches
conducted on 21 December 2026, no exact formula for six rows had
previously appeared in the searched sources.

Our result closes the six-row case.

\begin{theorem}\label{thm:main}
For every positive integer $n\ne16$,
\[
\gam(G_{6,n})=\left\lfloor\frac{41n+32}{15}\right\rfloor,
\]
and $\gam(G_{6,16})=46$.
\end{theorem}

The asymptotic density per vertex is $41/90\approx0.4556$, continuing
the decreasing sequence for $m=3,4,5,6$ shown in Table~\ref{tab:dens}.

\begin{table}[ht]
\centering
\begin{tabular}{@{}clcc@{}}
\toprule
$m$ & $\gam(G_{m,n})$ as $n\to\infty$ & per column & per vertex\\
\midrule
3 & $\lfloor 3n/2\rfloor+1$ & $3/2$ & $1/2=0.5000$\\
4 & $2n-\lfloor (n-9)/10\rfloor\ (n\ge49)$ & $19/10$ & $19/40=0.4750$\\
5 & $\lfloor(23n+26)/10\rfloor$ (nine exceptions) & $23/10$ & $23/50=0.4600$\\
6 & $\lfloor(41n+32)/15\rfloor$ (exception $n=16$) & $41/15$ & $41/90\approx0.4556$\\
\bottomrule
\end{tabular}
\caption{Exact formulas and asymptotic densities for fixed-height strips.}
\label{tab:dens}
\end{table}

\section{The column-pair dynamic program}

Write a labelling of $G_{6,n}$ by its columns $x_1,\dots,x_n$, where
$x_j\in\{0,1,2\}^6$, and put $x_0=x_{n+1}=0$ (the zero column). For a
vertex in row $i$ of column $j$, the closed-neighbourhood condition is
\begin{equation}\label{eq:col}
x_{j-1,i}+x_{j,i-1}+x_{j,i}+x_{j,i+1}+x_{j+1,i}\ge2,
\qquad x_{j,0}=x_{j,7}=0.
\end{equation}
Thus the condition on column $j$ depends only on the three consecutive
columns $x_{j-1},x_j,x_{j+1}$.

For $n\ge1$ and $a,b\in\{0,1,2\}^6$, define $V_n(a,b)$ to be the minimum
total weight $\sum_{j=1}^n\sum_i x_{j,i}$ over all column sequences
$x_1,\dots,x_n$ with $x_{n-1}=a$, $x_n=b$ (with the convention
$x_0=0$, so $V_1(a,b)=+\infty$ unless $a=0$, in which case
$V_1(0,b)=\sum_i b_i$), such that \eqref{eq:col} holds for every column
$j\le n-1$. If no such sequence exists, $V_n(a,b)=+\infty$. There are
$729$ possible columns and hence $729^2=531441$ states.

\begin{lemma}\label{lem:transition}
For $n\ge1$ and $b,c\in\{0,1,2\}^6$,
\[
V_{n+1}(b,c)=\sum_i c_i+\min\{\,V_n(a,b): a\in\{0,1,2\}^6,\
a_i+b_{i-1}+b_i+b_{i+1}+c_i\ge2\ \forall i\,\},
\]
where $b_0=b_7=0$ and the minimum over the empty set is $+\infty$.
Moreover,
\begin{equation}\label{eq:terminal}
\gam(G_{6,n})=\min\{\,V_n(a,b): a_i+b_{i-1}+b_i+b_{i+1}\ge2\ \forall i\,\}.
\end{equation}
\end{lemma}

\begin{proof}
A sequence counted by $V_{n+1}(b,c)$ consists of a sequence
$x_1,\dots,x_n$ ending in $x_{n-1}=a$, $x_n=b$, followed by
$x_{n+1}=c$, with \eqref{eq:col} holding for columns $1,\dots,n$. The
conditions for columns $1,\dots,n-1$ are exactly those in the definition
of $V_n(a,b)$; the remaining condition, for column $n$, is
$a_i+b_{i-1}+b_i+b_{i+1}+c_i\ge2$ for all $i$. Minimising over $a$ and
adding the weight of the new column $c$ gives the recurrence. For
\eqref{eq:terminal}, a full labelling must additionally satisfy
\eqref{eq:col} at column $n$, where $x_{n+1}=0$; this is precisely the
displayed condition on the final pair $(a,b)$, and every pair attaining
the minimum extends to a valid labelling of the same weight.
\end{proof}

The recurrence of Lemma~\ref{lem:transition} is a time-invariant
min-plus (tropical) linear map $V_{n+1}=T\otimes V_n$. In particular it
is homogeneous: $T\otimes(V+t\mathbf{1})=(T\otimes V)+t\mathbf{1}$ for
any constant $t$, with the convention $+\infty+t=+\infty$.

\section{The certificate and the induction}

All computations below are in exact integer arithmetic; no floating
point is involved in any comparison. The accompanying script
\texttt{verify\_m6.py} recomputes $V_n$ from the definition above
(using a componentwise suffix-minimum evaluation of the minimum in
Lemma~\ref{lem:transition}, which does not change its value) and checks
the following statement.

\begin{lemma}[Certificate]\label{lem:cert}
$V_{46}=V_{31}+41$ componentwise on all $531441$ states.
\end{lemma}

The script asserts this identity explicitly: the two vectors have the
same support (in fact every state is finite at both widths) and the
difference $V_{46}-V_{31}$ has minimum and maximum both equal to $41$.
It also outputs the values $\gam(G_{6,n})$ extracted via
\eqref{eq:terminal}; for the base widths $n=31,\dots,45$ these are
\begin{equation}\label{eq:base}
86,\,89,\,92,\,95,\,97,\,100,\,103,\,106,\,108,\,111,\,114,\,116,\,119,\,122,\,125,
\end{equation}
in agreement with $\lfloor(41n+32)/15\rfloor$.

\begin{proof}[Proof of Theorem~\ref{thm:main} for $n\ge31$]
By Lemma~\ref{lem:cert} and min-plus homogeneity, induction on $k\ge0$
gives $V_{31+15+k}=V_{31+k}+41$ for every $k$, i.e.\
$V_{n+15}=V_n+41$ for all $n\ge31$. Since the terminal condition in
\eqref{eq:terminal} depends only on the state $(a,b)$ and not on $n$,
it follows that
\[
\gam(G_{6,n+15})=\gam(G_{6,n})+41\qquad(n\ge31).
\]
The function $n\mapsto\lfloor(41n+32)/15\rfloor$ also increases by
exactly $41$ when $n$ increases by $15$, and by \eqref{eq:base} the two
agree for $n=31,\dots,45$, hence for every residue class modulo $15$
and therefore for all $n\ge31$.
\end{proof}

It remains to treat $n\le30$. The same dynamic program gives the exact
values in Table~\ref{tab:small}; each agrees with
$\lfloor(41n+32)/15\rfloor$ except at $n=16$, where the value is $46$
against the formula's $45$. As an independent audit, the values for
$n=1,\dots,10$ were recomputed by integer linear programming (minimise
$\sum_v f(v)$ subject to $f(N[v])\ge2$, $0\le f(v)\le2$ integer) and
agree with the table; see the accompanying script \texttt{audit\_m6.py}.
This completes the proof of Theorem~\ref{thm:main}. \qed

\begin{table}[ht]
\centering
\begin{tabular}{@{}rccccccccccccccc@{}}
\toprule
$n$ & 1&2&3&4&5&6&7&8&9&10&11&12&13&14&15\\
$\gam(G_{6,n})$ & 4&7&10&13&15&18&21&24&26&29&32&34&37&40&43\\
\midrule
$n$ & 16&17&18&19&20&21&22&23&24&25&26&27&28&29&30\\
$\gam(G_{6,n})$ & \textbf{46}&48&51&54&56&59&62&65&67&70&73&75&78&81&84\\
\bottomrule
\end{tabular}
\caption{Exact values for $n\le30$. All equal $\lfloor(41n+32)/15\rfloor$
except $n=16$ (bold), where the formula gives $45$.}
\label{tab:small}
\end{table}

\begin{remark}
The exceptional width $n=16$ is a boundary effect: the optimal
labellings are forced to pay one extra unit before the periodic regime
of period $15$ and increment $41$ takes over. The certificate width
$31$ is where the full state vector, not merely the optimum, becomes
exactly periodic; the formula itself already holds from $n=17$ onward.
\end{remark}

\section*{Declarations}
\textbf{Funding.} No funding was received for this work.
\textbf{Competing interests.} The author declares no competing
interests.
\textbf{Data and code availability.} The verification scripts
\texttt{verify\_m6.py} and \texttt{audit\_m6.py} accompany this note as
supplementary material; running the former reproduces
Lemma~\ref{lem:cert} and the base values \eqref{eq:base}.
\textbf{Use of generative AI.} Generative AI tools assisted with
literature search, the design and implementation of the computation,
and the drafting of this manuscript. All mathematical claims were
checked by exact computation as described above, and the author takes
full responsibility for the content.

\end{document}